\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{inputthm}{Theorem}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads

\kiwititle{One-sided persistence of fractional Brownian motion}{One-sided persistence of fractional Brownian motion with a power-saving error}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
For each Hurst index $0<H<1$, the probability that fractional Brownian motion stays below one up to time $T$ equals $C_H T^{-(1-H)}$ with a relative error $O_H(T^{-\delta_H})$, where both constants are positive. We construct a Markov realization in logarithmic time whose killed transition operators are compact. A summable perturbation argument gives the same form of asymptotic, with new constants, for continuous or integer observations from time one under a barrier of size $O(t^{H-\epsilon})$.
\end{abstract}
\maketitle

\section*{Introduction}
How likely is fractional Brownian motion to stay below a fixed level for a long time? Passing to logarithmic time converts this question into a problem about killing a stationary process. The covariance then decays exponentially, but a persistence exponent alone does not determine the leading constant. A compact transition operator gives a pure power with a positive leading constant. Molchan's theorem identifies the exponent.

\begin{inputthm}
Let $0<H<1$ and let $B_H$ be the centered Gaussian process on $[0,\infty)$ with continuous paths and covariance
\[
     \tfrac12(t^{2H}+s^{2H}-|t-s|^{2H}).
\]
For each such $H$ there exist $C_H,\delta_H>0$ such that, as $T\to\infty$,
\[
 \boxed{\displaystyle
 \Pr\{B_H(t)\le1,\ 0\le t\le T\}
   = C_H T^{-(1-H)}\left(1+O_H(T^{-\delta_H})\right).}             \tag{1}
\]
\end{inputthm}
Aurzada and Baumgarten~\cite[p.~2, after (1)]{ref1} recorded as open the question whether this probability has exact order $T^{-(1-H)}$. Molchan's exponent theorem and Aurzada's logarithmic bounds, recalled below, leave room for a slowly varying factor. For $H>1/2$, Aurzada, Guillotin-Plantard and Pène~\cite[Theorem 12]{ref3} gave an upper bound of the correct order. For $H<1/2$, Mönch~\cite[Theorem B]{ref2} proved an equivalent with a formula for the constant. At $H=1/2$ reflection gives the result. Earlier, Levernier et al.~\cite[(19)]{Levernier} proposed an approximate formula for $C_H$ and noted that the existence of the prefactor had yet to be proved. Theorem A gives a power saving for every Hurst index $H$, with no uniformity claimed at the endpoints.

Both theorems and their proofs were recorded on 12 December 2026~\cite{First}. Hashorva and Novikov~\cite[Theorem 1.1, $\tau=0$]{ref4}, in a preprint submitted to arXiv on 20 December 2026, obtain (1) with the explicit relative power $\min(H,1-H)$. They also treat two-sided intervals $[-\tau T^\alpha,T]$. Their Corollary 1.2 gives the same error power for survival below zero on $[1,T]$, the continuous case $b\equiv0$ of Theorem B. It also expresses Pickands' constant in terms of the limiting ratio of the two survival probabilities. Their method couples conditioned Gaussian vectors. Our power is unspecified. Part~II also treats moving barriers of either sign and integer observations.

We follow the approach of Aurzada, Mukherjee and Zeitouni~\cite{AMZ} for Markov chains in reading the persistence exponent from the leading eigenvalue of a killed transition operator. The key is a compact Markov realization of the process in logarithmic time. In the case $H>1/2$ the exponential terms of its covariance have mixed signs. We construct two scalar filtered coordinates together with the fast modes. Keeping just two slow coordinates permits compactness.

\Needspace{10\baselineskip}
\section*{Part I. The constant barrier}
\setcounter{section}{0}
\renewcommand{\theHsection}{I.\arabic{section}}
\renewcommand{\thesection}{I.\arabic{section}}

\section{The realization}

The stationary process $Y(t)=e^{-Ht} B_H(e^t)$ has covariance at lag $t\ge0$
\[
\begin{gathered}
r(t)=\tfrac12 e^{-Ht}+\tfrac12 e^{Ht}(1-(1-e^{-t})^{2H}) \\
=\tfrac12 e^{-Ht}+H e^{-(1-H)t} +\sum_{j\ge2} c_j e^{-(j-H)t}, \quad c_j=\frac{(-1)^{j+1}}2{2H\choose j}.
\end{gathered}
\]
The binomial series is absolutely convergent at zero as $|c_j|=O_H(j^{-1-2H})$, by the gamma ratio formula. Throughout, individual Ornstein–Uhlenbeck coordinates of rate $\lambda$ are stationary with variance one, driven by independent two-sided standard Brownian motions via $dV=-\lambda V\,dt+\sqrt{2\lambda}\,dW$.

If $H<1/2$, all the displayed coefficients are positive. Use one independent coordinate for each term and let $Y$ be their sum weighted by the square roots of these coefficients. The sum converges in mean square at each time. In particular there is a coordinate of rate $H$ with nonzero weight. If $H=1/2$ use a single coordinate of that rate.

If $H>1/2$, set $\lambda_j=j-H$, $d_j=-c_j>0$, and write $w_H=1/2$, $w_{1-H}=H$. Then
\[
 D:=\sum_{j\ge2}\lambda_j d_j=\sum_{a\in\{H,1-H\}} a w_a ,
\]
since $r'(0+)=0$ and the derivative series converges absolutely. Let
\[
 d_{aj}=d_j a w_a/D,\qquad b_{aj}=\sqrt{d_{aj}(\lambda_j^2-a^2)}.
\]
Use independent coordinates $V_{aj}$ of rate $\lambda_j$ for each $a,j$. Add two more coordinates
\[
 X_a(t)=\sum_{j\ge2} b_{aj}\int_{-\infty}^t e^{-a(t-s)}V_{aj}(s)\,ds,
             \qquad Y(t)=X_H(t)+X_{1-H}(t).                            \tag{2}
\]
For a single rate $\lambda>a$ the convolution in (2), before weighting, has covariance
\[
          \frac{(\lambda/a)e^{-a|t|}-e^{-\lambda|t|}}{\lambda^2-a^2}.
\]
Indeed its spectral density in the convention of Fourier transforms of covariances is $2\lambda/((\lambda^2+\xi^2)(a^2+\xi^2))$. The weighted variances sum to $\sum_j b_{aj}^2/[a(a+\lambda_j)]<\infty$ by the definition of $D$. Thus (2) is meant as a sum of the individual integrals in $L^2$. No pointwise sum of their forcing terms is needed. The covariance of $Y$ is exactly $r$. In every realization we use the continuous modification of $Y$, which exists by equality of the Gaussian finite-dimensional laws and the increment bound $\mathbf E|Y(t)-Y(s)|^2=O(|t-s|^{2H})$ for bounded lags.

Denote the full state by $Z(t)$ and its invariant law by $\mu$. It is a Markov process. In (2), for example,
\[
 X_a(t)=e^{-at}X_a(0)+\sum_j b_{aj}\int_0^t e^{-a(t-s)}V_{aj}(s)\,ds
\]
in mean square. Thus the future depends on the state at zero and independent innovations only. These identities suffice for all deterministic-time Markov assertions by using countable dense sets of output times. In stationarity the coordinates may be whitened to independent standard normals. Indeed in (2) subtract from $X_a$ its regression $\sum_j b_{aj}V_{aj}/(a+\lambda_j)$ at that time, then normalize. The residual variance is strictly positive because each convolution has positive conditional variance even given its own endpoint. The two families are independent. In particular a translation in the $X_H$ coordinate alone has an $L^2(\mu)$ density relative to $\mu$ for each fixed translation. The same assertion holds for translations of the rate-$H$ coordinate when $H\le1/2$.

\section{Compact transitions}

For every $t>0$ the joint law of $(Z(0),Z(t))$ has a strictly positive density in $L^2(\mu\otimes\mu)$. To see this, use the whitened coordinates and the cross-covariance matrix $A$ viewed as an operator on the index $\ell^2$. Its norm is at most one by Cauchy–Schwarz. On the ordinary Ornstein–Uhlenbeck coordinates the corresponding block is diagonal with entries $e^{-\lambda t}$, square summable. Only finitely many rows and columns are added for the filtered coordinates, so $A$ is Hilbert–Schmidt.

Its norm is strictly less than one. Otherwise, by compactness, a nonzero Gaussian linear functional of the terminal coordinates would be determined by the initial state. Undo whitening, so this functional is a square-summable linear combination of terminal ordinary coordinates plus scalar multiples of the terminal filtered coordinates if present. In each driving noise the two response functions at lag $u\in(0,t)$, apart from the common factor $\sqrt{2\lambda_j}$, are
\[
      e^{-\lambda_j u},\qquad
      b_{aj}\frac{e^{-au}-e^{-\lambda_j u}}{\lambda_j-a}.
\]
They are linearly independent. Zero innovation variance forces both coefficients to vanish, separately in each noise. With no filters only the first response is needed.

Now apply singular value decomposition. Orthogonal coordinate changes of a Gaussian sequence are understood as mean-square Gaussian sums, invertible modulo null sets. In these coordinates the law consists of independent pairs of standard normals with correlations $s_i$ the positive singular values, and any unpaired coordinates are independent. The finite products of density ratios relative to the independent law form a martingale with squared $L^2$ norms $\prod_i (1-s_i^2)^{-1}$ over the included pairs. These are bounded since $\sum s_i^2<\infty$ and $\sup s_i<1$. The limit density is positive almost surely: the event that the product tends to zero belongs to the tail sigma-field of independent pairs, and the limit has mean one. This proves the assertion.

\section{Killing and strict positivity}

Let $D_-=\{z:Y(z)<0\}$ using the state output. On $L^2(D_-,\mu)$ use the killed semigroup
\[
   K_t f(z)=\mathbf E_z[f(Z(t))\mathbf1_{\{Y(s)\le0,\ 0\le s\le t\}}].
\]
Values at fixed times on the boundary have zero stationary mass. By the deterministic-time Markov property these are a semigroup of contractions. They are strongly continuous at zero by continuity in probability of the individual state coordinates, continuity of $Y$, and approximation by bounded continuous cylinder functions. Their kernels are dominated by the free kernels and so are Hilbert–Schmidt.

The killed kernel is strictly positive almost everywhere on $D_-\times D_-$. We show this without any support assumption on an infinite-dimensional state bridge. Fix $t>0$ and a smooth function $g$ on $[0,t]$ negative in its interior, with $g,g'$ zero at the endpoints. There is a deterministic Cameron–Martin translation of one driving Brownian motion on this interval that adds $g$ to $Y$ and leaves \emph{both full endpoint states unchanged}. For ordinary positive mixtures translate one ordinary coordinate by $g$ divided by its weight. To translate a coordinate of rate $\lambda$ by a smooth $v$ vanishing at zero, add drift $(v'+\lambda v)/\sqrt{2\lambda}$ to its noise. In (2) take just one $V_{aj}$ and set $v=(g'+ag)/b_{aj}$. Then $v$ vanishes at both ends and the corresponding convolution changes by exactly $g$.

Any stationary sample with both endpoint outputs negative has $Y+m g<0$ throughout the interval for some positive integer $m$, by continuity. If a positive-measure set of endpoint pairs received zero surviving mass, every such integer translation would still give it zero surviving mass by equivalence of translated noise laws. The union over $m$ contradicts the strictly positive free density of \S~I.2. This proves positivity.

\section{The exponent and the prefactor}

By the Jentzsch theorem for a compact integral operator with almost everywhere strictly positive kernel, $K_1$ has a strictly positive simple eigenvalue $q$ at its spectral radius, no other peripheral eigenvalue, and positive right and left eigenfunctions $f,g$ normalized by $\langle g,f\rangle=1$. Therefore, for some $\delta>0$,
\[
 q^{-m}K_1^m=f\langle g,\cdot\rangle+O(e^{-\delta m})
\]
in operator norm, by the spectral radius formula on the complementary invariant subspace. By commutation and strong continuity, $K_s f=q^s f$ for all $s\ge0$ (the scalar multiplier is positive, multiplicative and continuous). Applying $K_s$ for $0\le s<1$ gives the same estimate at real times, with $q=e^{-\theta}$.

To treat the actual barrier, impose the original survival event up to physical time one, equivalently $Y(s)\le e^{-Hs}$ for all $s\le0$. This event has positive probability since a continuous centered Gaussian process assigns positive mass to every ball around zero in the uniform norm on a compact interval, applied to $B_H$ on $[0,1]$. At log time zero translate just $X_H$ by $-1$ in (2), or the ordinary rate-$H$ coordinate by minus the reciprocal of its output weight for $H\le1/2$. Continue with the same innovations. The entire future output is changed by $-e^{-Hs}$, so the remaining condition is exactly survival below zero. This statement holds almost surely since the shifted starting law is absolutely continuous, and the deterministic response is valid at every rational time and hence by continuity.

The translated subprobability law at zero has density $h$ supported on $D_-$ and dominated by the density of the same shift of the unrestricted stationary law. Thus $h\in L^2(\mu)$ by \S~I.1 and $h\ge0$ is nonzero. Future innovations remain independent of this initial condition. In the next scalar product $1$ denotes the indicator of $D_-$. Hence for $T\ge1$
\[
    \Pr\{B_H(t)\le1,\ 0\le t\le T\}
     =\langle h,K_{\log T}1\rangle
     =T^{-\theta}\left(\langle h,f\rangle\langle g,1\rangle+
                            O_H(T^{-\delta})\right).
\]
The leading product is finite and strictly positive. Finally the exponent theorem of Molchan (1999)~\cite{ref5}, or the two-sided logarithmic estimates of Aurzada, Theorem 1~\cite{ref6}, gives $\theta=1-H$. This proves (1).

\Needspace{10\baselineskip}
\section*{Part II. Moving boundaries and integer observations}
\setcounter{section}{0}
\renewcommand{\theHsection}{II.\arabic{section}}
\renewcommand{\thesection}{II.\arabic{section}}

\begin{inputthm}
Suppose $b:[1,\infty)\to\mathbb R$ is continuous, or given only at the positive integers for integer observations. Assume
\[
                  |b(t)|\le C t^{H-\epsilon}\qquad(t\ge1)
\]
for some $\epsilon>0$. In either of the two models there exist $c>0$ and $\delta>0$ such that, as $T\to\infty$,
\[
 \Pr\{B_H(t)\le b(t)\text{ at all observations }1\le t\le T\}
    =c T^{-(1-H)}(1+O(T^{-\delta})).                                 \tag{3}
\]
\end{inputthm}
For logarithmic barriers observed from zero, Aurzada and Baumgarten~\cite[Proposition 1]{ref1} gave bounds sharp up to logarithmic factors. For integer observations, the bounds of~\cite[Theorem 11]{ref3} include a loss of $\exp(c\sqrt{\log n})$ when $H<1/2$. Theorem B includes any constant barrier for integer observations, in particular zero. It also accommodates either sign of logarithmic drift. The prefactor can depend on the barrier and observation scheme.

\section{Comparison on unit intervals}

Use logarithmic time and regard $K=K_1$ as an operator on all of $L^2(\mu)$ by zero extension outside $D_-$. In block $[m,m+1]$ in log time, let $K_m^{(b)}$ be the transition with the actual tests, with no killing at unobserved endpoints. Write $q=e^{-(1-H)}$, $P=f\langle g,\cdot\rangle$ as in Part I with $f,g$ zero extended. We claim
\[
       \|K_m^{(b)}-K\|_{2\to2}=O(e^{-c_1m})                            \tag{4}
\]
for some $c_1>0$.

The log-time thresholds are bounded by $C e^{-\epsilon m}$, and the integer grid in this block has gaps at most $C e^{-m}$, including the distances to the two endpoints. The $H/2$-Hölder seminorm of $Y$ on a unit interval has finite mean by the Gaussian increment bound and the Kolmogorov continuity estimate with a sufficiently high moment. Thus except on an event of probability $O(e^{-Hm/4})$, the modulus at that mesh is $O(e^{-Hm/4})$. Moreover for every $0\le s\le1$ the supremum of $Y$ on $[0,s]$ has probability $O(\eta)$ to lie in $[-\eta,\eta]$, uniformly in $s$. Indeed write $Y(t)=r(t)Y(0)+W(t)$ with independent residual process. The covariance $r(t)$ is strictly positive by the defining fractional Brownian covariance and bounded below on this interval. Conditional on $W$, the supremum as a function of $Y(0)$ therefore increases with slope bounded below in the difference quotient sense. Use the bounded Gaussian density of $Y(0)$.

It follows that the two events defining the kernels differ on a set of stationary path probability $O(e^{-c_2m})$. The kernel for the symmetric difference is nonnegative, has this $L^1(\mu\otimes\mu)$ bound and is dominated by the free density of \S~I.2. That density belongs to $L^{2+\eta}$ for some $\eta>0$. Indeed for one correlated pair with correlation $s$ the likelihood ratio has moment of order $p$ under independence
\[
          (1-s^2)^{-(p-1)/2}(1-(p-1)^2 s^2)^{-1/2}
\]
when $(p-1)s<1$, by Gaussian integration. Use the strict bound on the largest singular value and summability of their squares. Interpolation in $L^2(\mu\otimes\mu)$ after zero extension gives exponentially small Hilbert–Schmidt norm and proves (4).

\section{Products of block operators}

Write $A=q^{-1}K$ and $A_m=q^{-1}K_m^{(b)}=A+E_m$. Then $\|A^j-P\|\le C e^{-c_3j}$ for $j\ge1$, and $\|E_m\|\le C e^{-c_1 m}$. Write $U_{r,m}=A_r\cdots A_{m-1}$, with empty product the identity. Expanding at the last perturbation gives
\[
             U_{r,m}=A^{m-r}+\sum_{j=r}^{m-1} U_{r,j} E_j A^{m-1-j}.
\]
The products are uniformly bounded by the discrete Gronwall inequality, equivalently by $C\prod_{j\ge r}(1+C\|E_j\|)$. For fixed $r$ the operators converge exponentially fast to
\[
         P+\sum_{j\ge r} U_{r,j} E_j P
             = f_r\langle g,\cdot\rangle,
                   \qquad \|f_r-f\|_2=O(e^{-c_1 r}).
\]
Indeed subtract the two expansions and convolve the exponentially decaying errors. The last term, where $A^0=I$, obeys the corresponding bound with a larger constant. Positivity gives $f_r\ge0$.

We claim $\langle 1,f_0\rangle>0$. For large $r$ the function $f_r$ has nonzero positive mass on $\{Y<-1\}$ by convergence to $f$. Also $f_0=U_{0,r} f_r$. Take $r$ so large that the transformed barrier exceeds $-1$ there whenever tested. Every initial output below $\min(b(1),0)-1$ and every terminal output below $-1$ lie strictly below the endpoint thresholds. The surviving joint measure between these two sets has a strictly positive density there. For continuous observations this follows by the negative bump translation on $[0,r]$ in \S~I.3, using endpoint strictness and continuity of the transformed barrier. For the discrete model the finitely many interior tests can likewise all be forced by the bump. The integral of $f_r(z^\prime)$ against the surviving joint measure on these two sets is therefore positive. Since $q^{-r}\ge1$, this integral is a lower bound for $\langle 1,f_0\rangle=\langle 1,U_{0,r} f_r\rangle$.

\section{The final partial interval}

For $\log T=m+s$, $0\le s<1$, let $v_{m,s}$ be the conditional probability of passing all actual tests in that last partial block, as a function of its initial state. Its norm is at most one. For the leading projection only initial outputs in $D_-$ matter, where
\[
                \|\mathbf1_{D_-}(v_{m,s}-K_s1)\|_2=O(e^{-c_4m})
\]
uniformly in $s$. Indeed whenever a test is present the mesh and supremum argument of \S~II.1 applies, using conditional Jensen to bound the squared norm by the stationary probability of disagreement. If no discrete test is present then $s=O(e^{-m})$, and a path from $D_-$ reaching zero must start within its modulus of zero. This also handles $s=0$, with $K_0$ the identity on $D_-$. By the adjoint eigenrelation $\langle g,K_s1\rangle=q^s\langle g,1\rangle$. Consequently the required probability equals
\[
 q^m\langle 1,U_{0,m}v_{m,s}\rangle
    =q^{m+s}\left(\langle 1,f_0\rangle\langle g,1\rangle+
                       O(e^{-c_5m})\right),
\]
proving (3).

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean development proves both the continuous level-one law and the two versions of Theorem B. It treats the last, possibly empty, observation block explicitly. For positivity in Theorem B it uses a uniform Cameron--Martin comparison with the level-one law.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/replays/check-p4a.sh}{replay script} in~\cite{Archive} lists the endpoints in \texttt{KiwiLean.P4a}: \texttt{one\_sided\_continuum}, \texttt{moving\_survival} and \texttt{integer\_survival}. They apply as $T\to\infty$ to any centered Gaussian process with the stated covariance and almost surely continuous paths. The development proves Molchan's exponent. The continuous-observation endpoint allows discontinuous barriers.

The package contains 255 Lean source files. The replay checks the 252 files needed by the two endpoint modules.

\kiwideclarations{Archive}{the theorems}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}


\begin{references}
\bibitem{ref1}
F.~Aurzada and C.~Baumgarten, Persistence of fractional Brownian motion with moving boundaries and applications, \emph{J. Phys. A} \textbf{46} (2013), 125007. Pinpoints in \arxivref{1301.0424}.

\bibitem{ref2}
C.~Mönch, Local structure at the maximum and sharp persistence asymptotics of rough fractional Brownian motion, \arxivref{2607.21374v2} (2026).

\bibitem{ref3}
F.~Aurzada, N.~Guillotin-Plantard and F.~Pène, Persistence probabilities for stationary increment processes, \emph{Stochastic Process. Appl.} \textbf{128} (2018), 1750--1771. Theorem numbers refer to the corrected \arxivref{1606.00236v2}.

\bibitem{ref4}
E.~Hashorva and S.~Novikov, Sharp persistence asymptotics for fractional Brownian motion, \arxivref{2612.33510v1} (2026).

\bibitem{ref5}
G. M.~Molchan, Maximum of a Fractional Brownian Motion: Probabilities of Small Values, \emph{Communications in Mathematical Physics} \textbf{205} (1999), 97--111. \doiref{10.1007/s002200050669}.

\bibitem{ref6}
F.~Aurzada, On the one-sided exit problem for fractional Brownian motion, \emph{Electron. Commun. Probab.} \textbf{16} (2011), 392--404. \arxivref{1101.5072}.

\bibitem{First}
A.~V\'azquez Velasco, \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/31502eb23d812eb377de83afa024d0364b12ca75/projects/fractional-brownian-persistence-and-conditioning/p4a-one-sided-survival.md}{Constant barrier} and \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/31502eb23d812eb377de83afa024d0364b12ca75/projects/fractional-brownian-persistence-and-conditioning/supporting/fractional/moving.md}{moving barriers and integer observations}, GitHub revision \texttt{31502eb23d}, 12 December 2026. Version 2.0.0, \doiref{10.5281/zenodo.25137867}.

\bibitem{AMZ}
F.~Aurzada, S.~Mukherjee and O.~Zeitouni, Persistence exponents in Markov chains, \emph{Ann. Inst. H. Poincaré Probab. Statist.} \textbf{57} (2021), 1411--1441.

\bibitem{Levernier}
N.~Levernier, M.~Dolgushev, O.~Bénichou, R.~Voituriez and T.~Guérin, Survival probability of stochastic processes beyond persistence exponents, \emph{Nat. Commun.} \textbf{10} (2019), 2990. \doiref{10.1038/s41467-019-10841-6}.

\bibitem{Archive}
A.~V\'azquez Velasco, \emph{kiwi-math-slopdrop},
version 3.0.0, Zenodo, 2026. \doiref{10.5281/zenodo.25792506}.
\end{references}
\end{document}